\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}

\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\theoremstyle{definition}

\newtheorem*{question}{Question}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\dest}[2]{\hyperref[#1]{#2}}
\newcommand{\prooftarget}[1]{\phantomsection\label{#1}}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{21 December 2026}

\title[Matrix and Jensen bounds for the Riemann xi function]{Finite-order matrix positivity and depth-independent Jensen bounds for the Riemann \texorpdfstring{$\xi$}{xi} function}
\hypersetup{pdftitle={Finite-order matrix positivity and depth-independent Jensen bounds for the Riemann xi function},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
We prove a lower bound for rational quadratic forms on the nontrivial zeros of the Riemann zeta function. For strictly proper rational tests with poles in the closed left half-plane and denominator degree at most $50\,000\,000$, the form on the rotated zeros dominates four fifths of the squared norm on their real projections. The proof uses verification to height $3\cdot10^{12}$ and a local zero count above it.

It follows that $B(s)=\log(\xi(1/2+\sqrt{s})/\xi(1/2))$ and $-B'(s)$ are matrix monotone through order $25\,000\,000$. The concave Jensen inequality for $B$ holds through output dimension $24\,999\,999$ with unrestricted input. At arbitrary dimension we construct a positive sum of resolvents that gives a factor $1-10^{-2000}$ once for an entire finite composition of positive maps and functions. The full Li coefficient form is positive definite through order $50\,000\,000$. We also give products with nonreal zeros that satisfy the finite bounds and the uniform approximate comparison. Exact Jensen for $B$ in all dimensions is equivalent to the Riemann hypothesis.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt
\tableofcontents
\medskip
\begin{center}
\textsc{Principal results}\par\smallskip
\small
\renewcommand{\arraystretch}{1.19}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.327\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.167\linewidth}@{}}
\toprule
\textbf{Hypotheses} & \textbf{Conclusion} & \textbf{Result / proof}\\
\midrule
Rational functions of degree at most $50\,000\,000$ as in Theorem B & A lower bound on the whole zero sum by the real sample norm & \dest{thm:sample}{Theorem B}, \dest{psample}{proof}\\
Unital positive map with output in $M_r$, $r<25\,000\,000$ & Jensen for $B$ and $B'$. Matrix monotonicity of $B,-B'$ through the next order & \dest{thm:main}{Theorem A}, \dest{pmain}{proof}\\
Any finite chain as in Theorem C & One factor $1-10^{-2000}$ independent of depth and dimension & \dest{thm:depth}{Theorem C}, \dest{pdepth}{proof}\\
Li and inverse-power moments & Positive definite Gram and Hankel forms & \dest{moments}{Section \ref*{moments}}\\
Rational time filters of order at most $25\,000\,000$ & Strict positivity for the multiplier $B'$ at every spatial momentum & \dest{refl}{Theorem D}\\
Conjugate pairs in a strip & Scaled bounds and a counterexample to their unrestricted extrapolation & \dest{cor:general}{Corollary \ref*{cor:general}}\\
\bottomrule
\end{tabularx}
\end{center}
\clearpage
\section{A logarithm and its derivative}
If the zeros of a convergent genus-zero product all lie on the negative real axis, its logarithmic derivative is a sum of positive real resolvents. Each resolvent reverses matrix order and satisfies the convex Jensen inequality. What remains true when the zeros come in conjugate pairs very close to that axis?

For the Riemann function the change of variable $s\mapsto 1/2+\sqrt{s}$ places the critical line on the negative axis. We use the normalization
\[
 \xi(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s),\qquad
 B(s)=\log\frac{\xi(1/2+\sqrt{s})}{\xi(1/2)},\qquad \phi(s)=B'(s).
\]
Here $\xi$ is defined by continuation and $B,\phi$ are considered on $[0,\infty)$. The functional equation makes the quotient inside the logarithm entire in $s$. For related scalar positivity questions see Sra~\cite{Sra}.

\begin{thm}\label{thm:main}
Let $1\le r\le 24\,999\,999$. If $X$ is a positive element of a unital $C^*$-algebra and $\Phi$ is a unital positive linear map into $M_r$, then
\[
 \phi(\Phi X)\preceq \Phi(\phi(X)),\qquad B(\Phi X)\succeq\Phi(B(X)).
\]
The input size is unrestricted. Both $-\phi$ and $B$ preserve matrix order through size $25\,000\,000$. In arbitrary output dimension one still has
\[
 B(\Phi X)\succeq (1-10^{-2000})\,\Phi(B(X)).
\]
This last estimate holds at every finite depth with the same factor (Theorem~\ref{thm:depth}). Exact Jensen for $B$ in all dimensions is equivalent to the Riemann hypothesis.
\end{thm}

The source of the finite bound is an interpolation estimate. Far above the verified height, on a band of width $U$, the zeros move by at most $1/(2U)$ in the rescaled variable when we project them onto the line. The rational functions in our tests have all their poles outside a larger disk. On the middle part of the band the cost of moving the samples is controlled by a polynomial derivative estimate linear in the degree.

For unrestricted dimension, the same estimate proves positivity on a carefully chosen finite space of rational functions. Compressing to this space replaces $\phi$ by a positive sum of real resolvents. The error is measured by a horizontal dilation of the argument. This choice is what allows a single factor to cover an arbitrarily long composition.
\section{A sampling estimate for the unverified tail}
For each nontrivial zero $\rho=\beta+i\gamma$ with $\gamma>0$, put $z_\rho=\gamma-i(\beta-1/2)$ and $\lambda_\rho=z_\rho^2$. Count zeros with multiplicities. The multiset is closed under conjugation in the $z$ coordinate. Put $T=3\cdot10^{12}$. Platt and Trudgian~\cite{PT} give $z_\rho=\gamma$ through height $T$. For a rational function let $F^\#(z)=\overline{F(\bar z)}$.

\begin{thm}\label{thm:sample}
For every strictly proper complex rational function $F$ of denominator degree $m\le 50\,000\,000$ with poles in $\{\Re z\le 0\}$,
\begin{equation}\label{eq:sample}
 \sum_{\gamma>0} F(z_\rho)F^\#(z_\rho)
 \ \ge\ \frac45\sum_{\gamma>0}|F(\gamma)|^2 .
\end{equation}
Both sums converge absolutely and the left side is real. A nonzero $F$ gives strict positivity.
\end{thm}

\textbf{Counting input.} For $U=2^jT$, $j\ge0$, each half-open interval $(v,v+32]$ in $[U/2,5U/2]$ contains between $2\log U$ and $8\log U$ ordinates. Indeed Hasanalizade, Shen and Wong~\cite[Corollary~1.2]{HSW} bound the error in $N(t)-\frac{t}{2\pi}\log\frac{t}{2\pi e}$ for $t\ge e$ by
\[
 0.1038\log t+0.2573\log\log t+9.3675.
\]
On this band each endpoint error is at most $0.51\log U$ (use $\log U>28$, $\log(5/2)<1$). The derivative of the main term is $\log(t/2\pi)/(2\pi)$, between $0.14\log U$ and $0.17\log U$. The half-open convention follows also by right limits. These bands and the subdivisions used below have endpoints on the length-32 grid.

\Needspace{5\baselineskip}
\prooftarget{psample}
\begin{proof}[Proof of Theorem~\ref{thm:sample}]
Absolute convergence follows from $N(t)=O(t\log t)$ and $F(z)=O(1/|z|)$. Conjugate pairing gives reality. We prove the stronger displacement estimate
\begin{equation}\label{eq:move}
 \left(\sum_{U<\gamma\le 2U}|F(z_\rho)-F(\gamma)|^2\right)^{1/2}
 \le 0.04\, S,\qquad
 S^2=\sum_{U/2<\gamma\le5U/2}|F(\gamma)|^2 .
\end{equation}
Only $m\ge1$ matters. Write $x=(t-3U/2)/U$, $R(x)=F(t)$, $M=m+\lceil\log U\rceil$, $N=64M$ and $L=3N$. We have $L/U<0.00321$, uniformly, since $(\log U+1)/U$ decreases.

\textbf{1. A controlled polynomial.} Write $R=P/D$, with $\deg P<m$ and $\deg D=m$. All roots of $D$ have real part at most $-3/2$. Pick $m+1$ distinct real samples $x_j$ in $[-1/2,1/2]$ with successive gaps at least $1/(2m)$. For example, take the first length-$32/U$ strip on the right of $-1/2+j/m$ for $0\le j<m$, and the last strip on the left of $1/2$ for $j=m$. The counting bound supplies a sample in each strip and $64/U<1/(2m)$. If $S=0$, interpolation already gives $R=0$.

For $|x|\le5/4$ each root contributes at most $1+(7/4)/(1/4)=8$ to $|D(x_j)/D(x)|$. Lagrange interpolation of $P$ gives
\[
 |R(x)|\le S\,8^m (7m/2)^m\sum_{j=0}^m\frac1{j!(m-j)!}
 \le S(56e)^m\le S e^{6m}.
\]
The Taylor polynomial $P_N$ of $R$ at zero through degree $N$ therefore has error at most $6Se^{6m}(1.01/1.25)^N\le Se^{-7M}$ on $|x|\le1.01$.

Set
\[
 W(x)=\sum_{j=0}^{N/2}\binom Nj (x^2)^j (1-x^2)^{N-j},
 \qquad Q(x)=W(x)P_N(x).
\]
On the real interval $[-1,1]$, $0\le W\le1$. For $0.9\le|x|\le1$ real we have $W\le0.8^N$ since $2|x|\sqrt{1-x^2}<0.8$. On $|\Re x|\le1/2$, $|\Im x|\le1/U$, we have $|1-W|\le0.87^N$. Indeed $|x|^2\le |1-x^2|$ and $2|x|\sqrt{|1-x^2|}<0.87$ there. For the second assertion put $a=(\Re x)^2$, $b=(\Im x)^2$. Then
\[
 |x|^2|1-x^2|\le(a+b)(1-a+b+\sqrt b)
 \le(1/4+U^{-2})(3/4+U^{-2}+U^{-1}).
\]
In each bound use the binomial sum with the smaller factor raised to at least $N/2$ and sum the binomial coefficients. Consequently
\begin{align}
 |Q|&\le Se^{-6M} &&(0.9\le|x|\le1,\ x\in\R),\nonumber\\
 |Q-R|&\le Se^{-2M} &&(|\Re x|\le1/2,\ |\Im x|\le1/U),\label{eq:approx}\\
 |Q(x)|&\le |R(x)|+Se^{-7M} &&(-1\le x\le1,\ x\in\R).\nonumber
\end{align}
This cutoff prevents a polynomial large at an unsampled band edge from invalidating an interior derivative estimate.

\textbf{2. Sampling the polynomial.} All unmarked $L^2$ norms below use Lebesgue measure on $[-1,1]$. The classical polynomial inequality
\[
 \int_{-1}^1 (1-x^2)^j|Q^{(j)}(x)|^2\dd x\le
 \frac{(L+j)!}{(L-j)!}\|Q\|_2^2\quad (0\le j\le L)
\]
follows by integrating by parts $j$ times. The resulting selfadjoint operator $(-1)^j\partial^j[(1-x^2)^j\partial^j]$ preserves polynomial degrees and hence diagonalizes on the orthogonal polynomials, with eigenvalues read from the leading coefficients. In particular $\|Q'\|_{[-.9,.9]}\le3L\|Q\|_2$ and
$\|Q^{(j)}\|_{[-.5,.5]}\le(3L)^j\|Q\|_2$.

Write $x_\gamma=\gamma/U-3/2$ and $\ell=32/U$. On a cell $I$ of length $\ell$, Cauchy--Schwarz gives $|Q(x)|^2\le2|Q(y)|^2+2\ell\int_I|Q'|^2$ for any $x,y\in I$. Average over sampled $y$ and integrate $x$. Sum the cells in $[-.9,.9]$ and add the cutoff tails. Put $H=U\log U$. There are at most $H$ samples in $[-1,1]$. Thus
\[
 \|Q\|_2^2\le\frac{32}{H}(1+\sqrt H e^{-7M})^2 S^2+
 18(32L/U)^2\|Q\|_2^2+2e^{-12M}S^2.
\]
Since the middle coefficient is below $0.19$, $\|Q\|_2\le7S/\sqrt H$.

Conversely, for $D_j=Q^{(j)}$, average the elementary cell estimate over Lebesgue $y$ and sum sampled $x$ using the upper count. On the middle band $U<\gamma\le2U$ this gives
\[
 \left(\sum|D_j(x_\gamma)|^2\right)^{1/2}
 \le\sqrt{H/2}\bigl(\|D_j\|_{[-.5,.5]}+
 \ell\|D_{j+1}\|_{[-.5,.5]}\bigr)
 \le\sqrt H(3L)^j\|Q\|_2 .
\]
Here $(1+96L/U)/\sqrt2<1$.

\textbf{3. Moving the samples.} Taylor expansion of $Q$ at the real samples, the triangle inequality in $\ell^2$, and \eqref{eq:approx} give the left side of \eqref{eq:move} at most
\[
 S\left[7\big(\exp(3L/(2U))-1\big)+2\sqrt H e^{-2M}\right]<0.04 S.
\]
Each ordinate occurs in at most three enlarged bands. Below $T$ there is no displacement. Hence the global $\ell^2$ displacement is at most $\eta=0.04\sqrt3$ times the real sample norm, also for $F^\#$. Apply Cauchy--Schwarz to the two cross terms and the error product to get \eqref{eq:sample}, since $1-2\eta-\eta^2>4/5$.
\end{proof}
\section{From a scalar square to a positive map}\label{matrix}
The functional equation pairs $\rho$ with $1-\rho$. In the variable $s$ their common zero is $-\lambda_\rho$. The paired Hadamard product~\cite[Lemma~2.1]{Sra}, normalised at zero, gives
\[
 B(s)=\sum_{\gamma>0}\log(1+s/\lambda_\rho),\qquad
 \phi(s)=\sum_{\gamma>0}\frac{1}{s+\lambda_\rho}.
\]
Take the branches continuous from $s=0$ and sum conjugate terms together. All $\Re\lambda_\rho>0$, since the first ordinate exceeds $14$. These expansions converge locally uniformly on the positive axis.

\prooftarget{pmain}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
We first prove the two finite bounds. The arbitrary-dimension approximation will follow from Theorem~\ref{thm:depth}. Take $y_1,\ldots,y_r\ge0$. By testing $F(z)=\sum_i a_i/(z^2+y_i)$ for arbitrary complex coefficients, Theorem \ref{thm:sample} gives
\[
 H_{ij}=\sum_\rho\frac1{(\lambda_\rho+y_i)(\lambda_\rho+y_j)},
 \qquad H\succeq0\quad(2r\le50\,000\,000).
\]
In this section all sums range over $\gamma>0$. This is the derivative kernel of $-\phi$. In an eigenbasis the derivative acts by entrywise multiplication with $H$ (differentiate the resolvent). The Schur product theorem and integration on ordered line segments give order preservation. Since
\begin{equation}\label{eq:integral}
 B(s)=\int_0^\infty[\phi(t)-\phi(t+s)]\dd t ,
\end{equation}
the same holds for $B$. Indeed the integrated difference up to $R$ is $B(s)+B(R)-B(R+s)$ and $\phi(R)\to0$, giving uniform convergence on compact $s$ intervals.

For $x\ge0$ the kernel
\[
 K_{ij}(x)=\sum_\rho
 \frac1{(\lambda_\rho+y_i)(\lambda_\rho+x)(\lambda_\rho+y_j)}
\]
is also positive semidefinite when $2r+2\le50\,000\,000$. Apply the same estimate to $zF(z)/(z^2+x)$ and $\sqrt{x}F(z)/(z^2+x)$ and add. Their two numerators produce $\lambda_\rho+x$. This extra pair of tests is what yields Jensen for unrestricted input dimension.

Let $Y=\Phi X$ have diagonal entries $y_i$ in its eigenbasis. For finite spectrum put $E_x=\Phi(1_{\{x\}}(X))$, $D_x=xI-Y$. Then the exact identity is
\[
 \Phi(\phi(X))-\phi(Y)=\sum_x K(x)\circ (D_x E_x D_x)\succeq0 .
\]
To check it for a single resolvent, expand
$(x-y_i)(x-y_j)=(x+\lambda-(y_i+\lambda))(x+\lambda-(y_j+\lambda))$
and use $\sum E_x=I$, $\sum x E_x=Y$. For general $X$, restriction to its commutative calculus gives a positive matrix-valued measure. The same calculation holds with an integral. Approximating the continuous factors by step functions gives a limit of sums of positive matrices. Apply the result to $tI+X$ and use \eqref{eq:integral}.

For a first unrestricted estimate put $a_\rho=\Re\lambda_\rho$ and $B_0(s)=\sum_\rho\log(1+s/a_\rho)$. This function is operator concave by the positive resolvent integral of the logarithm. For $\gamma>T$,
\[
 \frac{|\Im\lambda_\rho|^2}{a_\rho^2}
 \le\frac{\gamma^2}{(\gamma^2-1/4)^2}<2\cdot10^{-25}=:\epsilon,
\]
and it vanishes below. Thus $\Re(1/(s+\lambda_\rho))$ is between $(1-\epsilon)/(s+a_\rho)$ and $1/(s+a_\rho)$. Integration gives
$(1-\epsilon)B_0\le B\le B_0$. By operator Jensen~\cite{HP}, applied on the commutative algebra generated by the input,
\[
 B(\Phi X)\succeq(1-\epsilon)B_0(\Phi X)
 \succeq(1-\epsilon)\Phi(B_0(X))\succeq(1-\epsilon)\Phi(B(X)).
\] Theorem~\ref{thm:depth} below sharpens the factor to the one in Theorem~\ref{thm:main}. Under the Riemann hypothesis $B=B_0$ and the comparison has factor one.

Conversely exact Jensen in every size implies operator concavity by block compression. A nonnegative operator-concave function on the positive half-line is operator monotone. For completeness, if $A\preceq C$ then $C$ lies a fraction $1/t$ along the segment from $A$ to $A+t(C-A)$, $t\ge1$. Drop the nonnegative last term and let $t\to\infty$. By L\"owner's theorem~\cite{Simon} the function extends holomorphically across the positive axis into the upper half-plane. Its exponential must coincide there with the entire function $\xi(1/2+\sqrt s)/\xi(1/2)$. An off-line zero and its reflection give a zero in that half-plane, which is impossible.

In fact a strict failure can then be witnessed on real symmetric matrices by an average of two orthogonal conjugations. If every midpoint inequality held in finite dimensions, continuity would yield operator concavity, which we have just seen forces the Riemann hypothesis. A failing pair can be made real by the real block representation of complex Hermitian matrices, which preserves functional calculus. On their block diagonal sum take the average of the identity and conjugation by the block swap. The two diagonal blocks give the failing midpoint test. The output size of any such failure must exceed $24\,999\,999$.
\end{proof}

\section{One estimate for every finite depth}
The rough bound above compares each pole separately. To obtain a much smaller error, we use many rational tests at once. Their Gram matrices will realize a sum of real resolvents, with simultaneous control near zero and at infinity.
\begin{thm}\label{thm:depth}
There is a positive sum of real resolvents $\psi(s)=\sum_j v_j/(d_j+s)$, $v_j,d_j>0$, such that for $\alpha=1-10^{-2000}$,
\[
 \psi(s)\le\phi(s)\le\psi(\alpha s)\qquad(s\ge0).
\]
Consequently $U(s)=\int_0^s\psi(t)\dd t$ is nonnegative, operator monotone and operator concave, and
\[
 U(s)\le B(s),\qquad U(\alpha s)\ge\alpha B(s).
\]
Let $Y_0=X\succeq0$, $Y_j=f_j(\Phi_jY_{j-1})$ with positive linear maps between matrix algebras satisfying $\Phi_j(I)\preceq I$. Take each $f_j$ to be $B$ or any nonnegative operator-monotone function on $[0,\infty)$. For $\Psi=\Phi_q\cdots\Phi_1$, $F=f_q\circ\cdots\circ f_1$,
\[
 \boxed{\quad Y_q\succeq (1-10^{-2000})\,\Psi(F(X)) .\quad}
\]
For functions continuous at zero the same conclusion holds for subunital positive maps between unital $C^*$-algebras.
\end{thm}

\prooftarget{pdepth}
\begin{proof}[Proof of Theorem~\ref{thm:depth}]
\textbf{A finite functional with positive squares.}
Set $q_0=3400$, $V=2^{3400}T$, $\delta=10^{-2002}$, $\beta_0=1-\delta$. Keep the original terms for $\gamma\le V$. For $\gamma>V$ replace $1/(s+\lambda)$ in the real sum by
\[
 \frac{w}{\gamma^2+s},\qquad
 a=\Re\lambda,\quad b=\Im\lambda,\quad d=(a^2+b^2)/a,\quad w=\gamma^2/d .
\]
The replacement preserves the value at zero. We have $1-2/\gamma^2\le w\le1$ by $d=(\gamma^2+(\beta-1/2)^2)^2/(\gamma^2-(\beta-1/2)^2)$, where $\beta=\Re\rho$. Also $b^2/a^2\le2/\gamma^2$. Hence $\beta_0\le w(1-b^2/a^2)$ since $4/V^2<\delta$. Direct multiplication yields
\[
 \frac{w}{\gamma^2+s}\le \Re\frac1{\lambda+s}\le\frac{w}{\gamma^2+\beta_0 s}.
\]
Indeed the denominator of the middle expression in reciprocal form is $a+s+b^2/(a+s)=d+s(1-b^2/[a(a+s)])$. Thus the modified sum $\widetilde\phi$ satisfies $\widetilde\phi(s)\le\phi(s)\le\widetilde\phi(\beta_0s)$, using ordinary monotonicity for unchanged terms.

Let $\mathcal L f$ denote summation over $\gamma\le V$ at $\lambda_\rho$ with weight one, plus the real collar $V<\gamma\le5V/4$ at $\gamma^2$ with weight $w$. Denote its arguments by $\lambda$ and its positive weights by $w_\lambda$, counting multiplicities. The remaining tail of $\widetilde\phi$ already consists of positive real resolvents.

For every real rational $F$ with poles in the closed left half-plane and both numerator and denominator degrees at most $50\,000\,000$,
\begin{equation}\label{eq:finite}
 \mathcal L\left[F(\sqrt\lambda)^2\right]\ge \tfrac34\sum_{0<\gamma\le5V/4}|F(\gamma)|^2 .
\end{equation}
Here the bracket means evaluation on the prescribed principal square roots. Repeat the sampling argument only on the bands $(U,2U]$ ending at $V$ or earlier. Their enlarged bands fit in the sum, including the last one, because $5(V/2)/2=5V/4$. The collar has no displacement. The proof with unweighted real samples needs only degree bounds in the interpolation step, since convergence at infinity is no longer required. Use the larger of the two degrees and 1 for $m$. Finally subtract at most $0.01$ of the real sample sum for the collar weights. This proves \eqref{eq:finite}.

\textbf{Simultaneous compression.}
Use the space $\mathcal R$ spanned by
\[
 \lambda^j\ (0\le j<q_0),\qquad
 (\lambda+x)^{-j}\ (1\le j\le q_0,\ x\in\{0\}\cup\{2^i:0\le i\le6885\}).
\]
Its dimension is $n=6888\cdot3400=23\,419\,200$. On a common denominator each numerator has degree at most $n-1$. For a real basis column $v$ put $G_0=\mathcal L(vv^T)$, $G_1=\mathcal L(\lambda vv^T)$, $c=\mathcal L(v)$. Both Gram matrices are real and positive definite by \eqref{eq:finite}, using $r(z^2)$ or $zr(z^2)$ for $r\in\mathcal R$. There are more than $50\,000\,000$ distinct samples even on the first band. Partial fractions give linear independence.

The function $\psi_0(s)=c^T(G_1+sG_0)^{-1}c$ is a positive sum of real resolvents by diagonalising $G_0^{-1/2}G_1G_0^{-1/2}$ and omitting zero coefficients. Put $H(s)=\mathcal L((\lambda+s)^{-1})$. Completing the square gives
\begin{equation}\label{eq:minim}
 H(s)-\psi_0(s)=\min_{r\in\mathcal R}
 \mathcal L\left[\frac{(1-(\lambda+s)r(\lambda))^2}{\lambda+s}\right]\ \ge 0 .
\end{equation}
For the last sign put $J=1-(\lambda+s)r(\lambda)$ and use \eqref{eq:finite} on $zJ(z^2)/(z^2+s)$ and $\sqrt s J(z^2)/(z^2+s)$. Indeed the sum of their squares is $J(\lambda)^2/(\lambda+s)$. On the common denominator the numerator of $J$ has degree at most $n$ in $\lambda$. Thus both degrees of either test in $z$ are at most $2n+2$. This step uses simultaneous positivity on a whole test space.

\textbf{Error with the correct endpoint behaviour.}
For $s=0$ the choice $r=1/\lambda$ is exact. For $0<s<1/2$ take $x=0$. For $1/2\le s\le 2^{6885}$ choose a grid point with $x/2\le s\le3x/2$. In these two ranges prescribe the residual
\[
 J(\lambda)=-\frac{\lambda}{s}
       \left(\frac{x-s}{\lambda+x}\right)^{q_0}.
\]
If $x=s$ use $r=1/(\lambda+s)$ directly. Otherwise this comes from an allowed $r$ because $J(-s)=1$, so $(1-J)/(\lambda+s)$ has only the prescribed pole at $-x$ and is strictly proper. If $s>2^{6885}$ take $J=(-\lambda/s)^{q_0}$, giving a polynomial $r$ of degree $q_0-1$.

In the finite sum $1<|\lambda|\le(5V/4)^2+1<2^{6884}$ and $\Re\lambda\ge0.99|\lambda|$. The latter uses verification for $\gamma\le T$. In the first two ranges $|(x-s)/(\lambda+x)|\le1/2$ and it is also at most $2s/(|\lambda|+s)$, using $x\ge2s/3$ when $x>0$. In the last range $|\lambda|/s<1/2$. In the first two ranges bound two factors by $2s/(|\lambda|+s)$ and the other $q_0-2$ factors by $1/2$. In the last range use $|\lambda|/s<1/2$ on $q_0-1$ factors. In all cases
\[
 |J(\lambda)|\le 16\cdot2^{-q_0}\frac{s|\lambda|}{(|\lambda|+s)^2}.
\]
With $A(s)=\sum w_\lambda/(|\lambda|+s)^2$ this gives
\[
 0\le H(s)-\psi_0(s)
 \le 512\cdot4^{-q_0}s A(s),\qquad
 H(\beta_0s)-H(s)\ge \tfrac12\delta s A(s).
\]
For the first inequality, divide the squared residual by $|\lambda+s|\ge0.99(|\lambda|+s)$ and use $s|\lambda|^2\le(|\lambda|+s)^3$. For the second inequality integrate $\Re(\lambda+t)^{-2}\ge (1/2)(|\lambda|+s)^{-2}$ over $\beta_0s\le t\le s$, using the same angle bound. Since $A(\beta_0s)\le\beta_0^{-2}A(s)$ and $2048\cdot4^{-3400}<10^{-2002}$, the approximation error at $\beta_0s$ is smaller than that increment for $s>0$. Thus $\psi_0(s)\le H(s)\le \psi_0(\beta_0s)$.

Adding back the unchanged positive real tail to $\psi_0$ gives $\psi$. It follows that
$\psi(s)\le\widetilde\phi(s)\le\phi(s)\le\widetilde\phi(\beta_0s)\le\psi(\beta_0^2s)\le\psi(\alpha s)$.
Integration gives $U(s)\le B(s)$ and $U(\alpha s)\ge\alpha B(s)$. The latter follows by substituting $t=\alpha v$ in the integral. Each integral of a positive real resolvent is operator monotone and concave. The series converges uniformly on compact intervals by the bound at zero.

\textbf{Composition.}
Let $u_j=U$ when $f_j=B$, and $u_j=f_j$ otherwise. These are nonnegative operator-monotone, operator-concave functions~\cite{Simon}. At a possible jump at the endpoint zero in the matrix case, concavity and Jensen extend by finite spectral calculus. Indeed one can approximate the right-continuous extension diminished by the jump $a$ and then add $a s/(s+\varepsilon)$, letting $\varepsilon\downarrow0$. The diminished function is still nonnegative and operator monotone. We have
\[
 u_j(s)\le f_j(s),\qquad u_j(\alpha s)\ge\alpha f_j(s).
\]
For the unchanged functions the second inequality follows by concavity at zero. By scalar monotonicity, induction gives $(u_q\circ\cdots\circ u_1)(s)\ge\alpha F(s)$.

Put $V_j=u_q\circ\cdots\circ u_j$ and $V_{q+1}(s)=s$. Each $V_j$ is operator monotone and concave. Functional calculus and Jensen give
\[
 V_{j+1}(Y_j)\succeq V_j(\Phi_j Y_{j-1})
 \succeq\Phi_j\big(V_j(Y_{j-1})\big).
\]
For the second step restrict to the algebra generated by $Y_{j-1}$, so the positive map is completely positive there. Add the missing mass $I-\Phi_j(I)$ at zero to obtain a unital map and drop the nonnegative term involving $V_j(0)$ after applying Jensen~\cite{HP}. Iteration from $j=q$ down to $1$ gives $Y_q\succeq\Psi(V_1(X))\succeq\alpha\Psi(F(X))$. This proves Theorem~\ref{thm:depth} and the one-stage estimate in Theorem~\ref{thm:main}.
\end{proof}

\section{Li coefficients and inverse powers}\label{moments}
In this section extend $z_\rho=\gamma-i(\beta-1/2)$ to negative ordinates also. Put $w(z)=(z+i/2)/(z-i/2)$, so $w(z_\rho)=1-1/\rho$. Following the symmetric convention in \cite{BL}, let $\ell_0=0$ and define the Li coefficients by symmetric summation over all nontrivial zeros,
\[
 \ell_j=\lim_{V\to\infty}\sum_{|\gamma|\le V}\bigl(1-(1-1/\rho)^j\bigr).
\]
Pairing $\rho$ with $1-\rho$ makes these sums convergent and gives $\ell_{-j}=\ell_j$. 
\begin{prop}\label{li}
The order-$n$ matrix
\[
 \mathcal G_n=\left[\ell_j+\ell_k-\ell_{|j-k|}\right]_{j,k=1}^{n}
\]
is strictly positive definite for $n\le 50\,000\,000$.
\end{prop}
\begin{proof}
For an arbitrary vector $b$ use $F(z)=\sum_{j=1}^n b_j(1-w(z)^j)$. It is strictly proper with one pole of order at most $n$ on the imaginary axis, and $w^\#=1/w$. Use Theorem \ref{thm:sample} on $F(z)$ and $F(-z)$ to cover both halves. Since $z_{1-\rho}=-z_\rho$, the pairing is exhaustive. On summing over both halves,
\[
 \sum_\rho (1-w(z_\rho)^j)(1-w(z_\rho)^{-k})
 =\ell_j+\ell_{-k}-\ell_{j-k}.
\]
This gives the quadratic form of $\mathcal G_n$. For $b\ne0$ the rational function is nonzero, by the highest nonzero power. This proves positivity simultaneously for arbitrary linear combinations, including those with many cancellations at infinity.
\end{proof}

\begin{cor}
Let $a_j=\sum_{\gamma>0}\lambda_\rho^{-j}$. The two Hankel matrices $(a_{i+j+1})$ and $(a_{i+j+2})$, $0\le i,j<r$, are positive definite for $r\le25\,000\,000$.
\end{cor}
\begin{proof}
Use respectively $F(z)=z^{-1}p(z^{-2})$ and $F(z)=z^{-2}p(z^{-2})$ for $\deg p<r$. The proof works for real or complex coefficients.
\end{proof}

\section{Reflection at nonzero spatial momentum}
Use $\phi$ as a Euclidean Fourier multiplier $C(p_0^2+p^2)$ with spatial momentum of length $p$. It is nonnegative by conjugate pairing. Let $f$ be a positive-time profile with strictly proper rational Laplace transform $r=A/D$ in lowest terms, all poles in the open left half-plane. The order is $\deg D$ counting multiplicity. The inverse transform is a sum of polynomially weighted decaying exponentials.

For a term $(p_0^2+p^2+z^2)^{-1}$ with $\Re z>0$, Fourier inversion in $p_0$ gives $e^{-w|t|}/(2w)$ where $w=\sqrt{p^2+z^2}$ has positive real part. Pairing the kernel at $t+u$ against $\overline{f(t)}f(u)$ gives the reflected form
\[
 Q_p(r)=\sum_{\gamma>0}
 \frac{r(w(z_\rho))r^\#(w(z_\rho))}{2w(z_\rho)},\qquad
 w(z)=\sqrt{p^2+z^2}.
\]
Indeed $\Re w(z)\ge\Re z$ by the square-root formula, so the absolute double integral for each term is bounded by $\|f\|_\infty^2/(2\gamma^3)$. This justifies termwise reflection.

\begin{thm}\label{refl}
For all $p\ge0$ and all nonzero filters of order at most $25\,000\,000$,
\[
 Q_p(r)\ \ge\ \frac45\sum_{\gamma>0}\frac{|r(w(\gamma))|^2}{2w(\gamma)}>0 .
\]
\end{thm}

\begin{proof}
Set
\[
 w(z)=\sqrt{p^2+z^2},\qquad F(z)=\frac{r(w(z))}{\sqrt{2w(z)}} .
\]
Use the analytic branches on $\Re z>0$ positive on the real axis. The summand is $F(z_\rho)F^\#(z_\rho)$. Both sample sums converge absolutely since $F(z_\rho)=O(\gamma^{-3/2})$ for fixed $p$. In the sampling proof of Theorem~\ref{thm:sample}, rationality was used only for the local analytic bound before Taylor truncation. We establish that bound with $M=2m+\lceil\log U\rceil$, $m=\deg D$.

Put $P=\sqrt{U^2+p^2}$. For $|z-3U/2|\le5U/4$, $|w(z)|\le3P$ and $\Re w(z)\ge P/24$. For $p\le4U$ use $\Re w(z)\ge\Re z\ge U/4$. For $p>4U$ use $\Re(w(z)^2)\ge p^2-25U^2/16$. Pick $m$ samples $t_j$ from $[U,2U]$ separated successively by $U/(2m)$ or more, as in the sampling proof. Their frequencies $v_j=w(t_j)$ are between $P$ and $2P$. Squaring gives
\[
 |w(z)-v_j|\le12 U^2/P,\qquad
 |v_i-v_j|\ge |i-j|U^2/(4mP).
\]
Every pole ratio is at most $1+5\cdot24=121$. The square-root prefactor contributes at most $\sqrt{48}<7$. Interpolating the degree-$<m$ numerator at the $v_j$ yields
\[
 |F(z)|\le 7\cdot121^m\frac{(96m)^{m-1}}{(m-1)!}S
 \le 7(121\cdot96e)^m S \le e^{6M} S ,
\]
where $S^2$ sums $|F(\gamma)|^2$ in the enlarged band. The middle inequality uses $m^{m-1}/(m-1)!=m^m/m!\le e^m$. The cutoff, derivative and displacement estimates now apply unchanged. This gives at least $4/5$ of the real sample sum. That sum is strictly positive for nonzero $r$.
\end{proof}

This statement bounds the total order of the transform of the entire test profile. It gives a finite family of test classes for a scalar two-point function. The argument provides no conclusion on all positive-time profiles.
\section{A general inequality for logarithms of products}
The sampling and approximation arguments depend on the location and local counts of the roots. A family with an off-axis pair shows the limit of both conclusions.

\begin{cor}\label{cor:general}
Fix an integer $D\ge1$ and $T_D=3\cdot10^{12}D^2$. Let $\mathcal Z$ be a locally finite conjugation-invariant multiset in $\Re z\ge2$, $|\Im z|\le1/2$, with $\sum_{z\in\mathcal Z}|z|^{-2}<\infty$. Suppose the points with $\Re z\le T_D$ are real. On each band $[U/2,5U/2]$ for $U=2^jT_D$, $j\ge0$, suppose a number $b_U\in[1,U]$ exists such that every half-open subinterval of length 32 contains between $2b_U$ and $8b_U$ real projections, counted with multiplicity. Set
\[
 B_{\mathcal Z}(s)=\sum_{z\in\mathcal Z}\log(1+s/z^2).
\]
Use the branches vanishing at zero. Then the sampling comparison holds through degree $50\,000\,000D^2$, and the exact one-step Jensen comparison holds through output size $25\,000\,000D^2-1$. The arbitrary-size, arbitrary-depth comparison holds with the common factor
\[
 \alpha_D=1-10^{-2000D}.
\]
\end{cor}
\begin{proof}
In the sampling proof replace $H$ by $Ub_U$ and keep $M=m+\lceil\log U\rceil$. The cell estimates are unchanged. The sample count is bounded by $H\le U^2$, and $L/U<0.00321$ still holds. The enlarged bands overlap at most three times irrespective of the values of $b_U$. The analytic part uses only the strip width, the real part bound and conjugation symmetry. The sums for the exact rational square tests converge by the assumed summability.

For the uniform comparison set $q_0=3400D$, $V=2^{q_0}T_D$, $\delta=10^{-2002D}$ and end the dyadic grid at $2^{6885D}$. We have $5T_D/4<2^{42D}$, since $D^2\le 4^{D-1}$, so the bound $|\lambda|<2^{6884D}$ still holds on the finite part. The dimension of the rational space is $(6885D+3)3400D\le23\,419\,200D^2$. Hence the required degree fits in the sampling bound. Finally $4/V^2<\delta$ and $2048\cdot4^{-3400D}<\delta$ follow from the inequalities for $D=1$. The two horizontal dilations cost at most $2\delta<10^{-2000D}$. The rest of the proof is identical.
\end{proof}

\textbf{Why the loss cannot simply be removed.}
Take the integers $2,3,\ldots$ and adjoin $T_D+1\pm i/4$. The count condition holds with $b_U=5$. This product passes the finite tests and the uniform-depth estimate. The product $\exp B_{\mathcal Z}$ extends to an entire function by normal convergence and has a nonreal zero in the upper half-plane, so the Pick argument forces an exact Jensen failure. This example gives no assertion about the actual zeta zeros. Thus for any prescribed finite test size and any positive tolerance, both comparisons can hold while unrestricted Jensen fails.

\section{Two finite controls}\label{control}
We record small examples in which an off-axis pair is present by construction. None of the large orders in the preceding results comes from a numerical eigenvalue calculation.

\subsection{A negative direction seen by rational compression}
Take $\lambda$ equal to the squares of $1,\ldots,7,15/2+i/4,15/2-i/4$. Use the ordered functions $1,(\lambda+j^2)^{-1}$ for $j=0,\ldots,7$, with the constant first. Form the two Gram matrices $G_0,G_1$ as in \eqref{eq:minim} with unit weights on these nine points. They are rational by conjugate pairing. For each matrix the signs of the leading principal determinants, in order, are
\[
 +,\ +,\ +,\ +,\ +,\ +,\ +,\ -,\ - .
\]
These signs can be checked by ordinary rational elimination. For example, write the leading $8\times8$ block as $\left(\begin{smallmatrix} A&b\\ b^T&d\end{smallmatrix}\right)$ with $A$ of size $7$. Then $(-A^{-1}b,1)$ gives the negative value $d-b^TA^{-1}b$ at the eighth step. The integer ratios in the accompanying calculation describe this finite spectrum only.

\subsection{A compression with opposite signs}
We compare $B$ with a product built from $1,3$ and $2\pm i/4$ on the same matrix, positive map and testing vector. Put
\[
 B_{\rm toy}(s)=\log\left((1+s)(1+s/9)
 \left|1+\frac{s}{(2+i/4)^2}\right|^2\right).
\]

Put $n=13$, $x_i=8i/n$ for $0\le i\le n$, and $y_j=(x_{j-1}+x_j)/2$ for $1\le j\le n$. Form
\[
 w_i=\frac{\prod_j(x_i-y_j)}{\prod_{k\ne i}(x_i-x_k)},\quad
 V_{ij}=\frac{\sqrt{w_i}}{x_i-y_j},\quad
 G=V^TV,\quad W=VG^{-1/2}.
\]
Partial fractions of $\prod_j(t-y_j)/\prod_i(t-x_i)$ give $w_i>0$, $\sum w_i=1$, and $\sum_i w_i/(x_i-y_j)=0$. Thus $G$ is diagonal positive and $W$ is an isometry with $W^T XW=Y$, where $X=\operatorname{diag}x$ and $Y=\operatorname{diag}y$. The map is compression by $W$. Equivalently use the active corner of $A\mapsto(A+JAJ)/2$ with $J=2WW^T-I$.

For the rational column $c$ specified below, the unit vector $G^{1/2}c/\sqrt{c^TGc}$ gives Jensen gap
\[
 \mathcal D(f)=
 \frac{\sum_j G_{jj}c_j^2 f(y_j)
 -\sum_i w_i(\sum_j c_j/(x_i-y_j))^2 f(x_i)}{c^TGc}.
\]
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Function & Normalized gap & Evidence\\
\midrule
$B$ & $+1.6441143784\cdot10^{-30}$ & Numerical value, sign by Theorem~\ref{thm:main}\\
$B_{\rm toy}$ & $-5.8085301973\cdot10^{-28}$ & Rational interval for the sign\\
\bottomrule
\end{tabular}
\end{center}
For the strict inequality for $B$, use the distinct $y_j$ in Section~\ref{matrix}. The rational functions $1/(z^2+y_j)$ are independent, so $K(x)$ is positive definite. The compression of each input atom is rank one with all coordinates nonzero, and the spectra interlace strictly. The Schur product in the gap is a nonsingular diagonal congruence of $K(x)$. The same holds at every translation in \eqref{eq:integral}.

The test vector is fixed by the following integer list. The first twelve entries of $10^{32}c$ are
\begin{center}
\begingroup\footnotesize
\begin{tabular}{@{}r@{\quad}r@{}}
$2669938482149489028906147951$ & $-183151983223739098488900657003$\\
$4000044644632401544055504441784$ & $-42194734379453484486407738930160$\\
$256804132991321688865212995969281$ & $-989846392014458465944433161089050$\\
$2543836617781088875755925965854923$ & $-4471653884064273328626758572804771$\\
$5405428713851685431163613028709798$ & $-4424373123863666330418919384505182$\\
$2344701594711979954176950836550242$ & $-726522487615359646064573538414969$\\

\end{tabular}
\endgroup
\end{center}
Read the entries across each row, starting at the top, and take $c_{13}=1$. Only the choice of this direction used a numerical search. To certify the sign for $B_{\rm toy}$, proceed as follows. Scale each positive rational log argument into $[1,2]$ by powers of two. For $u$ in this interval put $z=(u-1)/(u+1)$. Truncating $2\sum_{j\ge0}z^{2j+1}/(2j+1)$ after 90 terms leaves a remainder in $[0,2z^{181}/(181(1-z^2))]$. Apply this also to $\log 2$. Propagating the lower and upper bounds according to the signs of the rational coefficients gives
\[
 -5.808531\cdot10^{-28}<\mathcal D(B_{\rm toy})<-5.808530\cdot10^{-28}.
\]
Rounding each entry of $c$ to ten decimal places gives a gap between $5.68$ and $5.69$ times $10^{-27}$ for this synthetic product. At eleven places its gap lies between $-6.32$ and $-6.30$ times $10^{-29}$. These signs depend on the basis and the direction. The displayed magnitude for $B$ was evaluated at 90 decimal digits and is independent of the argument for its sign.

\Needspace{14\baselineskip}
\subsection{An exact resolvent test on the four synthetic points}
For the derivative of $B_{\rm toy}$ an even smaller failure can be exhibited without logarithms. Write $\lambda$ for the column of squares of $1,3,2+i/4,2-i/4$, in that order. Let $Y=\operatorname{diag}(1,2,3,4)$ and set $E_{ij}=(\lambda_i+j)^{-1}$ for $1\le i,j\le4$. The Cauchy matrix $E$ is invertible. The vector $v=E^{-1}(0,0,i,-i)^T$ is real and rational by conjugation, with $v^TE^TEv=-2$. For
\[
 X=\begin{pmatrix}Y&\mathbf1/10\\ \mathbf1^T/10&5\end{pmatrix},
 \qquad \Pi(M)=M_{1:4,1:4},
\]
the Schur complement shows $X\succ0$. Block inversion gives
\begin{align*}
 v^T\big(\Pi(B_{\rm toy}'(X))-B_{\rm toy}'(Y)\big)v
 &=\sum_{j=1}^4\frac{(Ev)_j^2}{100(5+\lambda_j)-\sum_{k=1}^4(\lambda_j+k)^{-1}}\\
 &=-\frac{355135489286332494264}{160582704291912683063825}.
\end{align*}
Here $\mathbf1$ is the column of four ones. Both negative forms concern the synthetic product.

\section{A question about the degree bound}
\begin{question}
For the strip and local counting hypotheses of Corollary~\ref{cor:general}, let $m(D)$ be the largest degree for which \eqref{eq:sample} holds uniformly over all admissible multisets. What is the sharp asymptotic behaviour of $m(D)$ as $D\to\infty$?
\end{question}
The lower bound is $50\,000\,000D^2$. The example with a conjugate pair gives a finite upper bound for each $D$ by the Jensen implication and the obstruction to analytic continuation. Its argument gives no bound on the first failing dimension. Finding the smallest separating test requires controlling cancellation among the real samples as the rational degree increases.
\bibliographystyle{plain}
\bibliography{Xi-positivity}
\end{document}